\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Sharp second-order minimax risk for missing-mass estimation},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Pois}{\operatorname{Pois}}
\title{Sharp second-order minimax risk for\\missing-mass estimation}
\author{Christopher D. Long}
\date{21 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Given $n$ independent draws from an unknown discrete law, we estimate
the probability that the next draw reveals a new symbol. We prove
that the excess worst-case squared risk of the Good--Turing estimator
over the minimax risk is asymptotic to $0.897437313468\ldots\,n^{-4/3}$.
The constant is $|a_1|[4b^2(3b-1)^2]^{1/3}$, where $a_1$ is the
largest negative zero of the Airy function and $2b e^{2b}=2$.
A nonlinear correction using the numbers of singletons and doubletons
attains the second-order bound. For the lower bound we hide a small
diffuse component among equally probable symbols. An exact identity
for its conditional score leads to the same Airy equation.
After the first two terms the minimax risk has a positive remainder
of order $n^{-3/2}$.
\end{abstract}

\section{Introduction}
Let $p=(p_i)_{i\ge1}$ be a probability law on the positive integers.
In $n$ independent observations let $N_i$ count occurrences of $i$
and let $F_j=\#\{i:N_i=j\}$ for $j\ge1$. The missing mass
\[
 M=\sum_i p_i\ind_{\{N_i=0\}}
\]
is the conditional probability of a new symbol on the next draw.
The Good--Turing estimate is $F_1/n$ \cite{Good}. Write
\[
 R_n=\inf_{\widehat M}\sup_p \E_p(\widehat M-M)^2,\qquad
 G_n=\sup_p \E_p(F_1/n-M)^2,
\]
where the infimum runs over estimators based on the ordered sample.
The support size is unrestricted and unknown. The target is the
realized missing mass.

Let $x$ be the positive solution of $xe^x=2$, and set
\begin{equation}\label{constants}
 b=e^{-x}=x/2,\quad K=b+b^2,\quad d=3b-1,\quad c=bd,\quad
 C=|a_1|(4c^2)^{1/3},
\end{equation}
where $a_1$ is the rightmost zero of $\Ai$. In particular $d>0$,
$K=0.608036786522\ldots$ and $C=0.897437313468\ldots$.

\begin{theorem}\label{main}
For the fixed sample experiment,
\begin{equation}\label{result}
 R_n=K n^{-1}-C n^{-4/3}+D_n n^{-3/2},\qquad
 \frac{c}{\sqrt K}\le\liminf_{n\to\infty}D_n
 \le\limsup_{n\to\infty}D_n<\infty .
\end{equation}
Moreover $G_n=K/n+O(n^{-2})$. Consequently
$\lim_{n\to\infty} n^{4/3}(G_n-R_n)=C$.
\end{theorem}

The coefficient $C$ measures the improvement possible over
Good--Turing in worst-case risk. A uniform law with about $n/x$
symbols nearly maximizes the risk of Good--Turing. Under such a law
the singleton and doubleton counts indicate how close the risk is
to its maximum. The statistic we use is
\begin{equation}\label{stat}
 Y=\frac{nb-(1-2b)F_1-2F_2}{\sqrt n}.
\end{equation}
Section~\ref{upper} gives a correction $H_n$ for which
$F_1/n+H_n(Y)/\sqrt n$ attains the first two terms of
\eqref{result} with error $O(n^{-3/2})$. The theorem leaves open
whether $D_n$ converges.

\subsection{Prior work}
Rajaraman, Thangaraj and Suresh \cite{RTS} bounded the minimax risk
and the worst-case risk of Good--Turing. Acharya, Bao, Kang and
Sun \cite{ABKS} identified the leading Good--Turing constant and
showed that the class of uniform laws has a smaller minimax constant.
Skorski \cite{Skorski} obtained a uniform expansion of the
Good--Turing risk. Painsky \cite{Painsky} studied alternatives
obtained by optimizing risk bounds. Yi and You
\cite[Theorem~2.1]{YY} proved that $nR_n\to K$ over all discrete laws.
The entropy-constrained analysis in \cite[Theorem~2]{Long} gives
$G_n-R_n\le n^{-4/3+o(1)}$ in the unrestricted case. Theorem~\ref{main}
determines the asymptotic equivalent of this difference.

Eigenvalue problems have a long history in second-order minimax
theory, including the work of Berkhin and Levit \cite{BL} on normal
means. Sudijono, Dobriban and Tchetgen Tchetgen \cite{SDT} obtained
an Airy correction of order $n^{-4/3}$ in randomized experiments.
We use the same general idea of matching a differential inequality
for the estimator with a prior based on the ground state. The
missing-mass problem requires both a uniformly valid statistic for
the loss in first-order risk and a family of laws whose observed
score has the matching coefficient. We derive these two objects
directly in the multinomial experiment.

\subsection{Scales and proof outline}
Use the notation
\[
 Z=\frac{F_1-nM}{\sqrt n},\qquad
 e=n^{-1/2},\qquad \delta=n^{-1/6},\qquad e=\delta^3 .
\]
We work with risk multiplied by $n$. Up to a nonnegative square and
an $O(n^{-1})$ error, the risk of $Z$ is $K-ev$, where
$v\ge0$ and $\E Y=v+O(e)$. The leading cross term in the corrected
risk is $2c\E H_n'(Y)$. Balancing $H_n^2$, $H_n'$ and $ev$ suggests
$H_n(y)=\delta G(\delta y)$, where
\[
 G(s)^2+2cG'(s)=s-C.
\]
Writing $G=2cu'/u$ gives the Airy equation with a linear potential.
The zero of $u$ at the origin makes this formal rule singular.
The proof must retain uniform control within bounded distance of
$v=0$. In the lower bound the same region makes a strictly positive
contribution to the next remainder.

\section{Two fixed-sample identities}\label{identities}
Write $z_i=np_i$, let $\mu=\sum_i p_i\delta_{z_i}$ be the
probability measure placing mass $p_i$ at $z_i$, and define
\[
 B=\int e^{-z}\dd\mu,\qquad
 \ell(z)=(1-2b+z)e^{-z},\qquad q=b-\int\ell\,\dd\mu,
 \qquad v=\sqrt n\,q .
\]
Since $\ell'(z)=(x-z)e^{-z}$, the maximum is $\ell(x)=b$.
The ratio of $b-\ell(z)$ to $\min\{(z-x)^2,1\}$ has a positive
lower bound by Taylor expansion at $x$ and separation away from $x$.

\begin{lemma}\label{risk}
Uniformly in $p$,
\begin{equation}\label{mom}
 \E Z^2=K-q-(B-b)^2+O(n^{-1}),\qquad \E Y=v+O(e).
\end{equation}
There are absolute positive constants $L,\gamma$ such that
$\PP(|Y-v|>t)\le L\exp(-\gamma t^2)$ for $t\ge0$.
\end{lemma}
\begin{proof}
We recall the risk calculation \cite{Skorski,Long}. Diagonal terms
in $\E Z^2$ are
$p_i[(1-p_i)^{n-1}+z_i(1-p_i)^n]$. For an ordered pair $i\ne j$,
the two singleton events, the mixed events and joint absence give,
with $w=p_i+p_j$,
\[
 p_i p_j(1-w)^{n-2}\{(n-1)-2n(1-w)+n(1-w)^2\}
 =p_i p_j(1-w)^{n-2}(nw^2-1).
\]
Absolute summability follows from $\sum_i|\ind_{\{N_i=1\}}-
z_i\ind_{\{N_i=0\}}|\le2n$. For fixed $j=0,1,2,3$ and large $n$,
\begin{equation}\label{bin}
 |(1-w)^{n-j}-e^{-nw}|
 \le L n^{-1}(1+nw)^2 e^{-nw/2},\qquad 0\le w\le1 ,
\end{equation}
by expanding the logarithm up to $1/2$ and using exponential decay
beyond. Also $nw^2(1-w)^{n-2}=O(n^{-1})$ and
$\sum p_i^2 e^{-2z_i}=O(n^{-1})$. Summation gives
$\int(1+z)e^{-z}\dd\mu-B^2+O(n^{-1})$, which completes the
square as stated. Applying \eqref{bin} to $F_1,2F_2$ gives the
second assertion. Replacing one draw changes $Y$ by at most
$4/\sqrt n$. The bounded differences inequality \cite{McD} proves
the tail bound.
\end{proof}

For the uniform law on $m$ symbols with $m$ the nearest integer to $n/x$,
$q=O(n^{-2})$ and $B-b=O(n^{-1})$, proving the assertion about $G_n$.

\begin{lemma}\label{shift}
Let $j(1)=-(1-2b)$, $j(2)=-2$ and $j(k)=0$ otherwise. Put
$\Delta j(k)=j(k+1)-j(k)$. For any twice continuously differentiable
$H$ with $H,H',H''$ bounded by a fixed constant,
\begin{align}
 \E ZH(Y)&=\kappa\E H'(Y)+O(e),\label{stein}\\
 \kappa&=B\left[j(1)-\int\E\Delta j(\Pois(z))\dd\mu(z)\right],
 &|\kappa-c|&\le L(q+|B-b|).\label{kappa}
\end{align}
The error is uniform over the indicated class and all laws.
\end{lemma}
\begin{proof}
Let $X$ be the counts of the first $n-1$ draws. Define
$Y(X)=(nb+\sum_i j(X_i))/\sqrt n$, keeping $n$ fixed. Write
$H_i=H(Y(X)+e\Delta j(X_i))$. Conditioning on the final draw for
absence and using exchangeability for a singleton gives the exact
identity
\begin{equation}\label{remove}
 \E ZH(Y)=\sqrt n\,\E\sum_i p_i\ind_{\{X_i=0\}}
 \left[H_i-\sum_k p_k H_k+p_i H_i\right].
\end{equation}
The last term contributes $O(e)$ since
$\sum_i p_i^2(1-p_i)^{n-1}=O(n^{-1})$.
Taylor expansion of the difference yields
\[
 \E[U(j(1)-V)H'(Y(X))]+O(e),\qquad
 U=\sum_i p_i\ind_{\{X_i=0\}},\quad V=\sum_i p_i\Delta j(X_i).
\]
The means of $U,V$ are $B$ and $\int\E\Delta j(\Pois(z))\dd\mu(z)$
up to $O(n^{-1})$ by \eqref{bin}. Their variances are $O(n^{-1})$.
Indeed for either weighted sum the replacement of one draw can
affect only the two labels involved, each with at most two occurrences
in the other $n-2$ draws. The resampling variance bound \cite{ES}
gives an upper bound of
\[
 L n\sum_i p_i^3\PP\{\operatorname{Bin}(n-2,p_i)\le2\}
 \le L' n\sum_i p_i^3(1+z_i)^2e^{-z_i/2}=O(n^{-1}).
\]
Thus we may replace $U,V$ by their means and restore the last
draw in the derivative at total cost $O(e)$.

Differentiating $\E j(\Pois(z))=-z\ell(z)$ gives
$\E\Delta j(\Pois(z))=-\ell(z)-z\ell'(z)$.
At $\mu=\delta_x$ the coefficient is $b[j(1)+b]=bd$.
Subtract from this smooth bounded integrand a linear combination
of $1$ and $e^{-z}$ matching its value and derivative at $x$.
The residual is bounded in absolute value by a constant times
$b-\ell(z)$. Integration proves \eqref{kappa}.
\end{proof}

\section{The corrected estimator}\label{upper}
Let $u$ be the positive solution of
\begin{equation}\label{airy}
 -4c^2u''+su=Cu,\qquad u(0)=0,\qquad
 \int_0^\infty u^2\dd s=1 .
\end{equation}
It is a positive multiple of $\Ai((s-C)/(4c^2)^{1/3})$.
Set $G=2cu'/u$ on $(0,\infty)$. Direct differentiation gives
\begin{equation}\label{riccati}
 G^2+2cG'=s-C,\qquad G(s)\le2c/s.
\end{equation}
For the inequality, $su'-u$ decreases from zero up to $C$ and
then increases to zero, by \eqref{airy}. The simple zero and
$u''(0)=0$ give $G(s)=2c/s+O(s)$ with analytic regular part at zero.
At infinity $G^{(j)}(s)=O(s^{1/2-j})$ for $j=0,1,2$ by the Airy
expansions \cite[Sections 9.7 and 9.9]{DLMF}.
Integration against $u$ and $u'$ respectively gives
\begin{equation}\label{energy}
 \int_0^\infty (su^2+4c^2u'^2)\dd s=C,\qquad
 u'(0)^2=1/(4c^2).
\end{equation}

The next lemma gives a bounded replacement for the logarithmic
derivative. The term involving $J$ allows for variation of the
coefficient $\kappa$ in Lemma~\ref{shift}.

\begin{lemma}\label{corr}
For fixed $J\ge0$ there are functions $H=H_n$ with $H,H',H''$
uniformly bounded such that, for $Y,v$ as above,
\begin{equation}\label{bound}
 \E[H^2+2cH'+J(H')^2](Y)\le ev-C\delta^2+O(e),
 \qquad v\E|H'(Y)|=O(1).
\end{equation}
\end{lemma}
\begin{proof}
Choose a smooth function $\chi$ equal to one up to 1 and zero from
2 onwards, with values in $[0,1]$ and $|\chi'|\le L\sqrt{1-\chi}$.
One minus the square of a smooth step has these properties.
Choose a large fixed $k$, then a sufficiently large fixed $A$.
Put $z=y+A$, $s=\delta z$, $T=\delta^{-1/2}$. For $z\ge A/2$ use
\begin{equation}\label{rule}
 H(y)=H_0(y)+k/z^3,\qquad H_0(y)=\chi(s/T)\delta G(s).
\end{equation}
Use the same formula times a smooth factor rising from zero to one
as $z/A$ ranges from $1/4$ to $1/2$, and set $H=0$ for $z\le A/4$.
The bounds before \eqref{energy} show that the first two derivatives
and the function itself are bounded uniformly, also for large $A$
with fixed $k$.

For $z\ge A/2$, \eqref{riccati} implies
\[
 H_0^2+2cH_0'\le ez-C\delta^2+O(\delta^2/T^2).
\]
Indeed on $T\le s\le 2T$, after division by $\delta^2$, the
excess over $s-C$ is bounded above by
\[
 -(1-\chi)(s-C)+L\sqrt{1-\chi}/\sqrt T
\]
because $\chi^2-\chi\le0$. Its maximum is $O(T^{-2})$.
Beyond $2T$ the assertion is immediate. Since $H_0\le2c/z$,
adding $k/z^3$ changes the left side by at most
$-2ck/z^4+k^2/z^6$. Furthermore
\[
 |H_0'|\le L\big(z^{-2}+\delta^2\ind_{\{s\le2T\}}\big).
\]
First choose $k$ so that $2ck$ exceeds the coefficient of $z^{-4}$
from $2JH_0'^2$ by a fixed positive amount. Then enlarge $A$ to
absorb $k^2/z^6$ and $18Jk^2/z^8$. For a fixed $\eta>0$ this gives
\begin{equation}\label{slack}
 H^2+2cH'+J(H')^2\le ez-C\delta^2-\eta z^{-4}+O(e)
 \qquad(z\ge A/2).
\end{equation}

On $Y<-A/2$ the expected positive excess over $e(Y+A)-C\delta^2$
is bounded by $L_1\exp(-\gamma_1(v+A/2)^2)$ using
Lemma~\ref{risk}, including the first tail moment. The constants
are independent of sufficiently large $A$. On $|Y-v|\le A/4$,
an event of probability at least $1/2$, the negative term in
\eqref{slack} saves at least $\eta/(v+2A)^4$ pointwise.
Increasing $A$ once more covers the excluded tail for every $v\ge0$.
Now $e\E(Y+A)=ev+O(e)$. Finally $|yH'(y)|$ is uniformly bounded
since $\delta T\le1$, and $\E|Y-v|=O(1)$. This proves \eqref{bound}.
\end{proof}

Take the estimator
\[
 \widehat M=F_1/n+H_n(Y)/\sqrt n
\]
with the constants in Lemma~\ref{corr} fixed independently of $p,n$.
It may be clipped to $[0,1]$. Before clipping its risk times $n$ is
\begin{equation}\label{expand}
 K-ev-(B-b)^2+\E[H_n^2+2cH_n'](Y)
 +2(\kappa-c)\E H_n'(Y)+O(e)
\end{equation}
by Lemmas~\ref{risk} and \ref{shift}. The last cross term is bounded
above by
\[
 2L ev\E|H_n'(Y)|+(B-b)^2+L^2\E H_n'(Y)^2.
\]
Using Lemma~\ref{corr} with $J=L^2$ proves
$nR_n\le K-C\delta^2+O(e)$.

\section{A family with a hidden diffuse component}\label{lower}
Let $m$ be the nearest integer to $n/x$. A draw lands in a uniform population of
$m$ symbols with probability $1-t$. Otherwise it produces a fresh
symbol. Write $J$ for the number of fresh draws, $U$ for the number
of unobserved symbols in the uniform population, and $\mathcal Y$
for the observed positive profile $(F_1,\ldots,F_n)$. In this
experiment
\[
 M=t+(1-t)U/m .
\]
The observer does not know which singletons were fresh.

To see why this gives lower bounds for the stated problem, divide
$t$ equally among $L$ extra symbols and permute all $m+L$ labels
uniformly. Conditional on the profile, label assignment and sample
order are uniform and provide no further information about $M$.
A collision among the extra symbols has probability at most
$n^2/(2L)$. Otherwise the coupled profiles agree and the missing
masses differ by at most $n/L$. For actions in $[0,1]$ the change
in integrated squared loss is bounded by $n^2/(2L)+2n/L$, uniformly
over profile rules. Let $L\to\infty$ for each fixed $n$. The same
comparison applies to Good--Turing, so \eqref{mom} holds in the
limit with $\mu=(1-t)\delta_{n(1-t)/m}+t\delta_0$.

Parametrize this family by $v=d\sqrt n\,t$. Here $v$ is the
linear approximation to the center in Section~\ref{identities}.
Stationarity at $x$ and $b-\ell(0)=d$ give $q=dt+O(t^2+n^{-2})$
and $B-b=O(t+n^{-1})$. It follows that
\begin{equation}\label{family}
 \E_v Z^2=K-ev+O(e^2(1+v^2)).
\end{equation}

\begin{lemma}\label{proj}
For $0<t<1$, put
\[
 S_v=\frac{J-nt}{d\sqrt n\,t(1-t)},\qquad
 A=d(1-t)[t+(1-t)U/m].
\]
Then $S_v$ is the likelihood score for $(\mathcal Y,J)$ in the
parameter $v$, and
\begin{equation}\label{project}
 \E_v[Z\mid\mathcal Y]=\E_v[A S_v\mid\mathcal Y].
\end{equation}
Uniformly for $0<t\le1/2$,
$\|A-c\|_4=O(e(1+v))$ and $|\partial_v A|=O(e)$ at fixed data.
\end{lemma}
\begin{proof}
Fix a profile with $k$ observed symbols and $l$ singletons.
Up to a factor depending only on the profile, the joint probabilities
for $J=j$ are
\[
 w_j=\binom lj(m)_{k-j}\,t^j((1-t)/m)^{n-j},
\]
where $(m)_r$ denotes a falling factorial. Indeed one chooses the
fresh singletons and injects the remaining blocks of the sample
partition into the uniform population. Differentiation gives $S_v$.
Since $U=m-k+J$, the relation
\[
 (l-j)w_j=(j+1)\frac{1-t}{mt}(m-k+j+1)w_{j+1}
\]
sums to
$\E_v[l-J\mid\mathcal Y]=\E_v[J(1-t)U/(mt)\mid\mathcal Y]$.
At the lower endpoint either $J=0$ or $U=0$, so no term is lost.
Adding $J$ inside the conditional mean and subtracting $nM$
proves \eqref{project} after division by $\sqrt n$.
Finally $\E_v U/m=(1-(1-t)/m)^n=b+O(t+n^{-1})$ and
$\|U/m-\E_v U/m\|_4=O(e)$ by bounded differences. Differentiating
at fixed $U$ proves the last assertion.
\end{proof}

\section{The Bayes lower bound}
Use the ground state $u$ of \eqref{airy}. Multiply it by a smooth
cutoff equal to one up to $\log^2 n$ and zero from $\log^2 n+1$
onwards, obtained by translating a fixed decreasing step.
Renormalize in $L^2$ and call the result $u_n$. By exponential
Airy decay the changes in \eqref{energy} and in any fixed polynomially
weighted integrals of $u^2,u'^2$ are smaller than any inverse power
of $n$. Use prior density
\[
 p_n(v)=\delta u_n(\delta v)^2,\qquad
 F(v)=c\,p_n'(v)/p_n(v).
\]
For large $n$ the prior is supported in $0\le t\le1/2$. Ratios
are only needed where $p_n>0$. In this section unindexed expectations
include the prior.

\begin{lemma}\label{bayes}
The minimum integrated risk for the ideal experiment, multiplied
by $n$, equals
\begin{equation}\label{bayesid}
 K-C\delta^2+\E\Var(F\mid\mathcal Y)+O(\delta^4).
\end{equation}
\end{lemma}
\begin{proof}
Multiply \eqref{project} by the profile likelihood and the prior
density, and integrate. At fixed $(\mathcal Y,J)$ the score multiplies
the joint likelihood into its derivative. Integration by parts
has zero boundary terms and yields
\[
 \E[Z\mid\mathcal Y]=-\E[A p_n'/p_n+\partial_v A\mid\mathcal Y].
\]
This is the prior-score calculation underlying the van Trees method
\cite{GL}. Lemma~\ref{proj} shows that replacing the right hand side
by $-\E[F\mid\mathcal Y]$ costs $O(e)$ in $L^2$. Indeed
\[
 \E[(A-c)^2(p_n'/p_n)^2]
 \le L e^2\int_0^\infty (1+v^2)\delta^3 u_n'(\delta v)^2\dd v
 =O(e^2).
\]
Since $\|F\|_2=O(\delta)$ the resulting error in the squared norm
is $O(\delta^4)$.

By conditional least squares, the minimum normalized risk equals
$\E Z^2-\|\E[Z\mid\mathcal Y]\|_2^2$. From \eqref{family},
\[
 \E Z^2=K-\delta^2\int s u_n(s)^2\dd s+O(\delta^4),
 \qquad \E F^2=4c^2\delta^2\int u_n'(s)^2\dd s.
\]
Subtract the second expression from the first and restore
$\E\Var(F\mid\mathcal Y)$. Equation~\eqref{energy} proves
\eqref{bayesid}.
\end{proof}

Nonnegativity of the conditional variance already proves the sharp
second-order lower bound. For the next order we must measure how
well the profile can predict the prior score within a bounded
distance of zero in the $v$ coordinate.

\begin{lemma}\label{loss}
With the preceding prior,
\[
 \liminf_{n\to\infty}e^{-1}\E\Var(F\mid\mathcal Y)\ge c/\sqrt K .
\]
\end{lemma}
\begin{proof}
Write $S_v^o=\E_v[S_v\mid\mathcal Y]$ for the observed likelihood
score. On every compact subinterval of $(0,\infty)$,
\begin{equation}\label{information}
 \E_v[(S_v^o)^2]\le I+o(1),\qquad I=K/c^2,
\end{equation}
uniformly. In fact $J\sim\operatorname{Bin}(n,t)$, so
$\|S_v\|_4=O(n^{1/4})$ there by the binomial fourth moment.
By Lemma~\ref{proj}, $\|(A-c)S_v\|_2=O(n^{-1/4})$.
Now use \eqref{project}, conditional contraction and \eqref{family}.
The information in \eqref{information} concerns the profile alone.

On the same compact intervals the simple zero and \eqref{energy}
give uniformly
\begin{equation}\label{local}
 p_n(v)/e\longrightarrow v^2/(4c^2),\qquad
 p_n'/p_n\longrightarrow 2/v,\qquad F'(v)\longrightarrow -2c/v^2.
\end{equation}
For smooth $h$ compactly supported inside $(0,\infty)$ define
\[
 Q=h'(v)+h(v)(p_n'/p_n+S_v^o).
\]
Integrating the derivative of $h$ times the joint density of the
parameter and profile gives $\E[Q\mid\mathcal Y]=0$ and
$\E[FQ]=-\E[F'h]$. These identities use only a finite set of
profiles for each $n$. Hence
\[
 \E\Var(F\mid\mathcal Y)\ge
 \frac{(\E F'h)^2}{\E Q^2}.
\]
The observed score has mean zero at fixed $v$, so the denominator
integrates $(h'+hp_n'/p_n)^2+h^2\E_v[(S_v^o)^2]$ against $p_n$.
Insert \eqref{information} and \eqref{local}, integrate the cross
term $4vhh'$ by parts and obtain
\begin{equation}\label{quotient}
 \liminf e^{-1}\E\Var(F\mid\mathcal Y)\ge
 \frac{(\int_0^\infty h\dd v)^2}
 {\int_0^\infty[v^2h'^2+(2+Iv^2)h^2]\dd v}.
\end{equation}

For $I=1$ take
\[
 h_0(v)=\frac{1-(1+v)e^{-v}}{v^2}.
\]
It solves $-(v^2h_0')'+(2+v^2)h_0=1$ and integrates to one since
$h_0=-[(1-e^{-v})/v]'$. Multiplication by $h_0$ and integration
by parts give denominator one. To approximate it by admissible tests,
cut off below $\epsilon$ and above $2R$, with transition intervals
$[\epsilon,2\epsilon]$ and $[R,2R]$ and derivative bounds
$O(1/\epsilon)$ and $O(1/R)$. The energy errors vanish since
$h_0,h_0'$ are bounded near zero and are $O(v^{-2}),O(v^{-3})$
at infinity. Rescaling to $h_0(\sqrt I\,v)$ gives quotient
$1/\sqrt I$, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The comparison in Section~\ref{lower} bounds $nR_n$ below by
\eqref{bayesid}. Apply Lemma~\ref{loss} and use $\delta^4=o(e)$.
The upper estimate follows from \eqref{expand} and \eqref{bound}.
Finally Lemma~\ref{risk} and the rounded uniform law give the
claimed expansion for $G_n$.
\end{proof}

\section{Discussion}
The first-order maximum occurs near equal probabilities. In the lower
experiment, adding diffuse mass $t$ reduces the normalized risk by
$dt$ to first order. If a prior spreads $t$ over an interval of width
$w$, its squared score in the normalized experiment costs order
$1/(nw^2)$. Balancing these contributions explains the scale
$w=n^{-1/3}$. The exact score identity determines the coefficient
$b$ multiplying that cost before squaring, while the observable
statistic in \eqref{stat} gives the product $bd$ independently.

The bound in Lemma~\ref{loss} uses a fixed bulk size. Randomizing that
size can conceal information about the diffuse mass. An exact third
coefficient would require a matching analysis of the full profile and
of perturbations away from equal bulk probabilities. Theorem~\ref{main}
does not assume a power series for the risk.

\section*{AI disclosure}
OpenAI ChatGPT and Codex were used for proof discovery, manuscript
preparation, literature searches, proof checks and verification code.
The author is responsible for the paper. The proofs do not depend
on the computational checks.

\end{document}